\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=27mm,vmargin=24mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18476A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={YURI ODAGIRI},pdfsubject={Preprint},pdftitle={Composite integer parts of Pisot powers with dominant nonreal conjugates}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\repo}{https://github.com/ixixi/pisot-composite-floors}
\newcommand{\revision}{paper-20261224}
\title{\bfseries Composite integer parts of Pisot powers\\with dominant nonreal conjugates}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]\small \href{https://doi.org/10.5281/zenodo.25584564}{doi:10.5281/zenodo.25584564}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
Let $\alpha$ be a Pisot number. If a nonreal conjugate has largest modulus among the conjugates other than $\alpha$, we prove that $\fl{\alpha^{3^j}}$ is composite for infinitely many positive integers $j$. This extends a theorem of Lavi for cubic Pisot numbers. Eventual primality would force the integer parts to be congruent to $\pm1$ modulo $9$, fixing the correction to the trace. The triple-angle recurrence gives two subsequences on which the dominant pair forces opposite corrections despite the smaller conjugates. Under the same hypothesis on the nonreal conjugate, if the minimal polynomial has degree $d$ and reduces to $X^d$ modulo an integer $A\ge2$, the floors take each of the residues $0,-1$ modulo $A^{\fl{3^j/d}}$ infinitely often. For arbitrary Pisot numbers we also give a sufficient condition, in terms of trace parity and a $3$-adic limit, for the integer parts to be composite along an arithmetic progression of indices. The theorems, corollaries and conclusions of the examples are formalized in Lean.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 11R06, 11A51, 11B50.\par
\par}
\end{abstract}

\section{The question}

A Pisot number is a real algebraic integer $\alpha>1$ whose other conjugates over $\Q$ all have modulus less than one. We call these other conjugates \emph{proper}. An integer is composite if it is greater than one and is not prime.

Saito \cite[Problem~1.1]{Saito} asked whether $\fl{\alpha^{3^j}}$ is composite infinitely often for every cubic Pisot number. His result on reversible recurrences \cite[Corollary~1.6]{Saito} does not apply directly to $3^j$. Substituting $3^j$ into an integer linear recurrence with a constant inhomogeneous term gives $3^jP(3)=b$ for its characteristic polynomial $P$ and a constant $b$. Thus $P(3)=0$, so $3\mid P(0)$, whereas reversibility requires $P(0)=\pm1$.

Lavi \cite[Theorem~1.3]{Lavi} answered Saito's question when the two proper conjugates are nonreal. We extend this result to arbitrary degree under a dominance hypothesis.

\begin{theorem}\label{thm}
Let $\alpha$ be a Pisot number. Suppose there is a nonreal conjugate $z$ such that $|y|\le |z|$ for every proper conjugate $y$ of $\alpha$. Then
\[
 \bigl\{j\ge 1:\ \fl{\alpha^{3^j}}\ \text{is composite}\bigr\}
 \quad\text{is infinite.}
\]
\end{theorem}

The smaller conjugates may be real or nonreal. For other explicit families in every degree $d\ge2$, Hahn, Ismailescu, Kim and Kim \cite[Theorem~7]{HIKK} prove compositeness for every positive integer exponent.

Write $S$ for the set of conjugates, including $\alpha$, and put
\[
 n_j=3^j,\qquad t_j=\sum_{x\in S}x^{n_j},\qquad
 s_j=t_j-\alpha^{n_j},\qquad F_j=\fl{\alpha^{n_j}}\qquad(j\ge0).
\]
The sum $t_j$ is a rational integer, since it is an algebraic integer fixed by the Galois group of the splitting field. We have $s_j\to0$ and $F_j\to\infty$. Whenever $|s_j|<1$,
\begin{equation}\label{floor}
 F_j=t_j-h_j,\qquad
 h_j=\begin{cases}1&\text{if }s_j>0,\\0&\text{if }s_j\le0.\end{cases}
\end{equation}
Section~2 shows that eventual primality forces $h_j$ to stabilize, using congruences modulo $9$ without classifying the minimal polynomial modulo $2$. In the cubic case, the sign changes of $\operatorname{Re}(z^{n_j})$ suffice to contradict stabilization \cite[Lemma~5.1]{Lavi}. In higher degrees, sign changes alone give no bound on the size of the leading pair's contribution relative to the remaining terms. Section~3 shows that $\operatorname{Re}((z/|z|)^{n_j})$ exceeds $1/16$ and falls below $-1/16$ infinitely often. On these subsequences the smaller conjugates cannot affect the sign for large $j$.

When the minimal polynomial has a common divisor among its nonleading coefficients, the two corrections give congruences with a growing modulus.

\begin{theorem}\label{powers}
Let $\alpha$ be a Pisot number of degree $d$ with minimal polynomial
$X^d-A R(X)$ for some integer $A\ge2$ and $R\in\Z[X]$. Put $M_j=A^{\fl{3^j/d}}$. Then $M_j\mid t_j$ for all $j\ge0$. Under the nonreal dominance hypothesis of Theorem~\ref{thm}, the congruences
\[
 F_j\equiv0\pmod{M_j},\qquad F_j\equiv-1\pmod{M_j}
\]
exhaust all sufficiently large indices and each holds infinitely often.
\end{theorem}

In particular the first congruence gives composite floors for large $j$ on that subsequence, since $M_j$ is then composite. Corollary~\ref{family} realizes this phenomenon for every $d\ge3$ and $A\ge2$. A different question is whether an entire arithmetic progression of indices gives composite floors. Theorem~\ref{ap} supplies a sufficient condition, including some totally real cases.

\section{Two restrictions modulo nine}

The first restriction concerns the trace alone. For a companion matrix $M$ of the minimal polynomial, $t_j=\operatorname{tr}(M^{3^j})$. Thus the next lemma also follows from the prime-power trace congruence in \cite[Corollary~4.5]{BGW} with prime $3$. We give the direct argument used in the formal proof.

\begin{lemma}\label{nine}
For every $j\ge1$ we have $t_j\equiv t_1\pmod9$.
\end{lemma}
\begin{proof}
For a finite list of algebraic integers $x_i$ put $p_k=\sum_i x_i^k$. There exist algebraic integers $a,b$ with
\begin{equation}\label{cubes}
 p_3=p_1^3+3a,\qquad p_9=p_3^3+3a^3+9b.
\end{equation}
We induct on the list length, maintaining $p_3=p_1^3+3a$ and $9\mid p_9-p_3^3-3a^3$ in the ring of algebraic integers. Start with the empty list and $a=0$. On adjoining $y$, put $s=p_1$ for the old sum and $c=sy(s+y)$. Replace $a$ by $a-c$. The increment of $p_9-p_3^3$ is $-3p_3y^3(p_3+y^3)$. Modulo $9$ this is congruent to
\[
 -3s^3y^3(s^3+y^3)\equiv -3c^3
 \equiv 3\bigl((a-c)^3-a^3\bigr).
\]
This proves the induction.

If $p_1,p_3,p_9$ are rational integers, then $a,b$ are rational by \eqref{cubes}, hence integers. We have $p_3\equiv p_1\pmod3$, so $p_3^3\equiv p_1^3\pmod9$. Since $a^3\equiv a\pmod3$, \eqref{cubes} gives $p_9\equiv p_3\pmod9$. Apply this to the list of powers $x^{3^{j-1}}$ for $x\in S$ to get $t_{j+1}\equiv t_j\pmod9$.
\end{proof}

We use Lavi's return argument and periodicity of power sums \cite[Lemmas~2.1 and~3.2]{Lavi}. To choose $q=F_j$ after fixing $j$, we need a common starting index for all primes $q>3$ outside the classes $\pm1$ modulo $9$. The period may depend on $q$.

Let $K$ be the splitting field over $\Q$ and $D=[K:\Q]$. For a prime $q$ put
\[
 M_q=q^{2D}-1,\qquad a_q=v_3(M_q),\qquad J=1+v_3(D),
\]
where $v_3$ is the $3$-adic valuation normalized by $v_3(3)=1$. At a prime of $K$ above $q$ the residue degree $f$ divides $D$ since $K/\Q$ is Galois. Thus $q^f-1$ divides $M_q$. In the residue field, nonzero elements have order dividing $q^f-1$, and positive powers of zero are zero. Consequently
\begin{equation}\label{reduce}
 n_k\equiv n_j\pmod{M_q}\quad\Longrightarrow\quad t_k\equiv t_j\pmod q.
\end{equation}
Indeed, all conjugates are integral, and the prime ideal contracts to $(q)$ in $\Z$. Conjugates with the same reduction still contribute separately to the sum.

\begin{lemma}\label{return}
For any prime $q$ and $j\ge\max(J,a_q)$, there is an integer $L>0$ such that $t_{j+Lb}\equiv t_j$ both modulo $2$ and modulo $q$ for every integer $b\ge0$. In particular, $j\ge J$ suffices if $q>3$ and $q\not\equiv\pm1\pmod9$.
\end{lemma}
\begin{proof}
For every prime $p\ne3$ we have
\[
 a_p=v_3(p^2-1)+v_3(D).
\]
Indeed, for $u>1$ with $u\equiv1\pmod3$, cubing increases the valuation of $u-1$ by one since $u^2+u+1\equiv3\pmod9$. Raising $u$ to an exponent prime to $3$ preserves the valuation by the geometric sum formula. Apply these facts to $u=p^2$. Thus $a_2=J$, and $a_q=J$ for the primes in the last assertion. Also $a_3=0$ since $3\nmid M_3$.

For any prime $q$, write $M_p=3^{a_p}m_p$ with $3\nmid m_p$ for $p=2,q$. Choose $L>0$ divisible by both $\varphi(m_2)$ and $\varphi(m_q)$. Whenever $j\ge\max(a_2,a_q)$ and $k=j+Lb$ with $b\ge0$, Euler's theorem gives $3^k\equiv3^j$ modulo each $m_p$, and both powers vanish modulo $3^{a_p}$. By \eqref{reduce}, the two trace congruences hold throughout this progression.
\end{proof}

\begin{lemma}\label{primes}
If $F_j$ is prime for all sufficiently large $j$, then $F_j\equiv\pm1\pmod9$ for all sufficiently large $j$, and $h_j$ is eventually constant.
\end{lemma}
\begin{proof}
Take $j\ge J$ so large that for every $i\ge j$ we have $F_i=t_i-h_i$ and $F_i$ is a prime exceeding $3$. Put $q=F_j$. If $q\not\equiv\pm1\pmod9$, choose $k>j$ by Lemma~\ref{return} with $F_k>q$. The two floors are odd and $t_k,t_j$ have the same parity, so $h_k=h_j$. It follows that $q\mid F_k$, a contradiction.

By Lemma~\ref{nine}, the fixed residue $t_1$ modulo $9$ must belong to
\[
 \{-1,1\}\quad\text{if }h_j=0,\qquad
 \{0,2\}\quad\text{if }h_j=1
\]
at each sufficiently late index. These sets are disjoint.
\end{proof}

Using the earlier floor itself as the prime divisor lets us stop at modulus~$9$. Section~\ref{progressions} returns to arbitrary prime divisors.

\section{Oscillation in the presence of smaller conjugates}

We recall two facts about Pisot conjugates, recorded in \cite[Lemmas~5.10 and~5.12]{Variants}. Both also follow from the multiplicative relation theorem of Mignotte as stated in \cite[Lemma~1.1]{DHJ}. We include a common proof of the precise facts needed here.

\begin{lemma}\label{gap}
Let $z$ be a nonreal conjugate of $\alpha$. No positive power of $z$ is real. If a conjugate $x$ satisfies $|x|=|z|$, then $x=z$ or $x=\bar z$.
\end{lemma}
\begin{proof}
Choose $\sigma\in\operatorname{Gal}(K/\Q)$ with $\sigma z=\alpha$. Then $\sigma\bar z$ is a proper conjugate. An equality $z^n=\bar z^n$ for $n>0$ is impossible after applying $\sigma$ and taking absolute values.

Suppose $|x|=|z|$ and $x\notin\{z,\bar z\}$. Both $\sigma x$ and $\sigma\bar x$ have modulus less than one. But
\[
 1\le\left|\prod_{y\in S}y\right|\le \alpha\,|\sigma\bar z|.
\]
The product is a nonzero integer and the omitted factors have modulus less than one. Applying $\sigma$ to $x\bar x=z\bar z$ would therefore equate two products of different absolute values.
\end{proof}

A change of sign of the leading pair by itself need not determine the sign of a perturbed sum. The next lemma gives a fixed margin on two subsequences. It strengthens the sign conclusion used in the cubic case in \cite[Lemma~5.1]{Lavi}.

\begin{lemma}\label{escape}
Suppose $-1<u_j<1$, $u_j\ne0$, and $u_{j+1}=4u_j^3-3u_j$ for all $j\ge0$. Then $u_j<-1/16$ infinitely often and $u_j>1/16$ infinitely often.
\end{lemma}
\begin{proof}
Suppose $u_j\ge-1/16$ for $j\ge N$. If $-1/16\le u_j\le1/2$ at such an index, then $u_{j+1}\le3/16$ and
\[
 |u_{j+1}|=|u_j|(3-4u_j^2)\ge2|u_j|.
\]
The assumed lower bound keeps every subsequent term in $[-1/16,1/2]$. Repeated doubling contradicts boundedness since $u_j\ne0$. Thus $u_j>1/2$ throughout the tail. Now
\[
 1-u_{j+1}=(1-u_j)(2u_j+1)^2\ge 2(1-u_j).
\]
This again contradicts boundedness since $1-u_N>0$. Apply the same argument to $-u_j$ for the other assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Take $z$ as in the hypothesis, $r=|z|$ and $u_j=\operatorname{Re}((z/r)^{n_j})$. Cubing on the unit circle gives the recurrence in Lemma~\ref{escape}. The values $1$ and $-1$ would make $z^{n_j}$ real, and $0$ would make $z^{2n_j}$ real. Lemma~\ref{gap} excludes all three. It also shows that
\[
 \frac{s_j}{r^{n_j}}
  =2u_j+\operatorname{Re}\!\!\sum_{x\in S\setminus\{\alpha,z,\bar z\}}(x/r)^{n_j}
  =2u_j+o(1).
\]
Once the error has absolute value less than $1/8$, the two subsequences in Lemma~\ref{escape} give opposite signs of $s_j$. By \eqref{floor} both corrections occur infinitely often. Lemma~\ref{primes} excludes eventual primality. Since $F_j\to\infty$, infinitely many $F_j$ are composite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{powers}]
Write $3^j=kd+r$ with $0\le r<d$. For every conjugate $x$,
\[
 x^{3^j}=A^k R(x)^k x^r.
\]
Thus $t_j/A^k$ is an algebraic integer. Being rational, it is an integer. Now apply \eqref{floor}. The proof of Theorem~\ref{thm} gives both $h_j=0$ and $h_j=1$ infinitely often under the dominance hypothesis.
\end{proof}

\section{A criterion for composite floors on a progression}\label{progressions}

Call $j=j_0+Lr$ with $j_0,L\ge1$ a \emph{composite progression} if $F_j$ is composite for all sufficiently large integers $r$. The odd member of $\{t_j,t_j-1\}$ is $t_j-c_j$, where
\[
 c_j=1-(t_j\bmod 2).
\]
The parity choice $c_j$ can differ from the actual correction $h_j$ in \eqref{floor}.

\begin{theorem}\label{ap}
For every Pisot number the limit $\tau=\lim_j t_j$ in $\Z_3$ exists and depends only on the minimal polynomial modulo $3$. If there is no composite progression, then for some $h\in\{0,1\}$ and $\varepsilon\in\{-1,1\}$,
\[
 c_j=h\quad\text{for all sufficiently large }j,\qquad \tau=h+\varepsilon.
\]
If the floors are eventually prime, then also $h_j=h$ for all sufficiently large $j$.
\end{theorem}

We adapt Lavi's cubic trace argument \cite[Lemmas~4.1 and~4.2, Proposition~4.3]{Lavi} to arbitrary degree by testing the odd candidate at each index. If $c_j$ fails to stabilize, or stabilizes at $h$ with $\tau-h\notin\{-1,1\}$, a composite progression exists. We claim no converse.

\begin{proof}
Let $e=(e_1,\ldots,e_d)$ be the elementary symmetric functions of the roots of any monic integer polynomial of degree $d$, counted with multiplicity. Cubing every root induces an integer polynomial map $\Phi$ on $e$. In fact
\[
 \Phi_i(e)=e_i^3+3G_i(e),\qquad G_i\in\Z[e_1,\ldots,e_d],
\]
since the difference before division by $3$ vanishes modulo $3$ as a polynomial in the roots, and the quotient is an integral symmetric polynomial, hence a polynomial over $\Z$ in the $e_i$. Thus $\Phi(e)\equiv e\pmod3$ for integer vectors, and two vectors congruent modulo $3^m$ with $m\ge1$ have images congruent modulo $3^{m+1}$. For the minimal polynomial of $\alpha$, iterating from $e$ and $\Phi(e)$ gives $t_{j+1}\equiv t_j\pmod{3^{j+1}}$ in the first coordinate. Hence $\tau$ exists and $t_j\equiv\tau\pmod{3^{j+1}}$. Iterating from any two lifts of the same polynomial modulo $3$ gives the same limit.

Suppose there is no composite progression. Fix $j\ge J$ large enough that $b_j=t_j-c_j>1$. If a prime $q\mid b_j$ satisfies $a_q\le j$, Lemma~\ref{return} gives a progression starting at $j$ on which both trace residues modulo $2$ and $q$ recur. At every sufficiently late index $k$ on it, either $F_k$ is even or $F_k=t_k-c_k$ is divisible by $q$ since $c_k=c_j$ and $t_k\equiv t_j\pmod q$. Since $F_k\to\infty$, this is a composite progression.

Thus every prime $q\mid b_j$ satisfies $a_q>j$. This excludes $3$ and gives
\[
 v_3(q^2-1)\ge j+1-v_3(D)=:m_j.
\]
Only one of $q-1,q+1$ is divisible by $3$, so $q\equiv\pm1\pmod{3^{m_j}}$. Multiplication with multiplicity yields
\[
 t_j\equiv c_j+\varepsilon_j\pmod{3^{m_j}},\qquad \varepsilon_j\in\{-1,1\}.
\]
For $m_j\ge2$ the four possible sums are distinct modulo $9$. Lemma~\ref{nine} fixes both $c_j$ and $\varepsilon_j$. Taking the limit gives the assertion. Eventual primality excludes a composite progression and makes $F_j$ odd, so $h_j=c_j$ eventually.
\end{proof}

If $\deg\alpha\ge2$ and the hypothesis of Theorem~\ref{thm} fails, every proper conjugate of maximal modulus is real. There is only one such $\beta$, since an automorphism sending $\beta$ to $\alpha$ would send $-\beta$ to $-\alpha$, which cannot be a conjugate. In this case, which includes totally real cubics, $s_j/\beta^{n_j}\to1$. Thus $s_j$ eventually has the sign of $\beta$ since $n_j$ is odd.

\begin{corollary}\label{tests}
A composite progression exists if $t_1\bmod9\in\{3,4,5,6,7\}$. If there is a unique proper conjugate $\beta$ of largest modulus and it is real, a composite progression also exists whenever $\tau-\mathbf1_{\beta>0}\notin\{-1,1\}$.
\end{corollary}
\begin{proof}
The first assertion follows from $\tau\equiv t_1\pmod9$. In the second case $h_j=\mathbf1_{\beta>0}$ eventually by the preceding observation. In the absence of a composite progression this must be the eventual value of $c_j$ as well, since otherwise all sufficiently late floors would be even.
\end{proof}

\section{Examples}

The first two examples compare the precision needed in the trace test. Both progression conclusions already follow from Lavi \cite[Proposition~4.3 and Table~1]{Lavi}. In his notation $X^3-aX^2+bX-c$, the triples $(a,b,c)$ modulo $3$ are $(0,0,2)$ and $(2,0,1)$, giving $\tau\equiv-3$ and $-7$ modulo $81$, respectively.

\paragraph{A totally real cubic.}
The polynomial $X^3-3X^2+1$ has no rational root and has a root in each of $(-1,0)$, $(0,1)$ and $(2,3)$. Its largest root is Pisot. Newton's identities give $t_1=24\equiv6\pmod9$, so Corollary~\ref{tests} gives a composite progression.

\paragraph{A test modulo $27$.}
For $B\ge8$ with $B\equiv2\pmod6$, the roots of $X^3-BX^2+2$ lie in $(-1,0)$, $(0,1)$ and $(B-1,B)$ by sign changes. None is an integer, so the cubic is irreducible. Its two small roots $-b,a$ satisfy $b^2(B+b)=a^2(B-a)=2$, hence $a>b$. Thus $h_j=1$ eventually.

Reduction modulo $2$ gives $X^3$, so $c_j=1$. Since $t_1=B^3-6\equiv2\pmod9$, both parity and the trace modulo $9$ allow this correction. For the limit we may take $B=2$ since only the reduction modulo $3$ matters. The power sums of that lift satisfy $p_0=3$, $p_1=2$, $p_2=4$ and $p_k=2p_{k-1}-2p_{k-3}$ for $k\ge3$. Hence $\tau\equiv p_9\equiv20\pmod{27}$, which excludes both $0$ and $2$. Theorem~\ref{ap} gives a composite progression.

\paragraph{The multinacci family.}
For $d\ge3$ put $P_d(X)=X^d-X^{d-1}-\cdots-X-1$. Since $P_d(t)/t^d=1-\sum_{i=1}^d t^{-i}$ has positive derivative on $t>0$, its unique zero $\alpha_d\in(1,2)$ is simple. For any other root $x$, the triangle inequality gives $P_d(r)<0$ for $r=|x|$, since equality would force $1$ and $x$ to have the same argument. Hence $r<\alpha_d$. The identity
\[
 (X-1)P_d(X)=1-X^d(2-X)
\]
gives $1=r^d|2-x|\ge r^d(2-r)$. If $1<r<\alpha_d$, then $P_d(r)<0$ gives $r^d(2-r)>1$, a contradiction. Equality $r=1$ would force $x=1$, whereas $P_d(1)=1-d\ne0$. Thus all other roots have modulus less than one. A nonconstant monic integer factor omitting $\alpha_d$ would have a nonzero integer constant term of modulus less than one, proving irreducibility. The first three elementary symmetric functions are $1,-1,1$, so $t_1=1+3+3=7$. Corollary~\ref{tests} gives a composite progression in every degree $d\ge3$.

\paragraph{A parity obstruction.}
For $X^4-2X^3-X-1$, Descartes' rule and sign changes give exactly two real roots $\alpha\in(2,5/2)$ and $-b$ with $1/2<b<3/5$. The nonreal roots have squared modulus $1/(\alpha b)$, strictly between $b^2$ and $1$. The constant term argument again gives irreducibility.

Modulo $3$ the polynomial is $(X+1)(X-1)^3$, so $\tau=2$ by using this factorization as a lift. If there were no composite progression, Theorem~\ref{ap} would force $c_j=1$ for all sufficiently large $j$. But modulo $2$ every root satisfies $x^4=x+1$, hence $x^{16}=x$. As $x\ne0$, for $j\ge1$ the element $y=x^{3^j}$ satisfies $y^5=1$, so $y^3=y^8$. Summing in characteristic two gives $t_{j+1}\equiv t_j^8\equiv t_j\pmod2$. Since $t_1=11$, we have $c_j=0$ for $j\ge1$. Theorem~\ref{ap} gives a composite progression.

\paragraph{A family with prescribed divisibility.}
The following family separates the two trace choices even when the test in Theorem~\ref{ap} is inconclusive.

\begin{corollary}\label{family}
For integers $d\ge3$ and $A\ge1$, the unique positive root $\alpha$ of
\[
 Q_{d,A}(X)=X^d-2AX^{d-1}-A
\]
lies in $(2A,2A+1)$. It is a Pisot number of degree $d$ with a dominant nonreal pair. Thus infinitely many $F_j$ are composite, and for $A\ge2$ both congruences in Theorem~\ref{powers} recur infinitely often.

If $2\mid A$, infinitely many $F_j$ are even and composite. In that case $c_j=1$ for all $j\ge0$ and no prime dividing $A$ ever divides $t_j-c_j$. If $3\mid A$, then $\tau=0$.
\end{corollary}
\begin{proof}
The polynomial changes sign between $2A$ and $2A+1$. Fix a root $\alpha$ there. If $|x|\ge1$ for another root, subtract the equations $x=2A+A/x^{d-1}$ and $\alpha=2A+A/\alpha^{d-1}$. Factoring the difference gives
\[
 |x-\alpha|\le A|x-\alpha|\sum_{k=1}^{d-1}\alpha^{-k}|x|^{-(d-k)}
 \le \frac{A}{\alpha-1}|x-\alpha|.
\]
Since $\alpha>2A\ge A+1$, this forces $x=\alpha$. The root $\alpha$ is simple by differentiation. As in the multinacci example, the constant term of any monic factor omitting $\alpha$ proves irreducibility.

We have $Q_{d,A}(x)<0$ on $[0,2A]$. There are no negative roots for odd $d$. For even $d$ a negative root $-b$ must satisfy $b^{d-1}(2A+b)=A$, which has at most one positive solution. Hence a nonreal pair exists. Every nonreal root satisfies
\[
 A=|x|^{d-1}|2A-x|<|x|^{d-1}(2A+|x|),
\]
so $|x|>b$ if the negative root exists. Apply Theorem~\ref{thm} and, when $A\ge2$, Theorem~\ref{powers} with $R=2X^{d-1}+1$.

For every prime $p\mid A$, reduction modulo a prime above $p$ sends every conjugate to zero, hence $p\mid t_j$ even at the first indices. If $A$ is even this gives $c_j=1$, and $t_j-1$ avoids every prime divisor of $A$. The first congruence in Theorem~\ref{powers} then gives infinitely many even composite floors. If $3\mid A$, comparison with the lift $X^d$ gives $\tau=0$ by Theorem~\ref{ap}.
\end{proof}

For any finite set of primes, choose $A$ divisible by $6$ and by every prime in the set. The odd candidate $t_j-1$ then avoids all these primes at every index, although the actual floor is even infinitely often. For each such set, Lavi \cite[Proposition~6.2]{Lavi} constructs a totally real cubic Pisot number of norm one whose actual floors eventually avoid every prime in the set.

\section*{Formal verification}
The Lean 4.35.0 sources, pinned mathlib revision and build instructions are at
\href{https://github.com/ixixi/pisot-composite-floors/tree/paper-20261224}{\nolinkurl{https://github.com/ixixi/pisot-composite-floors}}.
The links below point to the \code{paper-20261224} snapshot of the proofs in the \code{PisotFloors} namespace.

The declaration \href{\repo/blob/\revision/PisotFloors/Main.lean}{\code{pisot\_composite}}
proves Theorem~\ref{thm} using the trace modulo $9$ and the oscillation of the dominant pair.
In \href{\repo/blob/\revision/PisotFloors/Family.lean}{\code{Family.lean}}, \code{Pisot.\allowbreak power\_\allowbreak dvd\_trace} and \code{Pisot.\allowbreak power\_\allowbreak choices} prove the trace divisibility and the two recurring congruences of Theorem~\ref{powers}, respectively.
The declaration \href{\repo/blob/\revision/PisotFloors/Criterion.lean}{\code{pisot\_\allowbreak progression\_\allowbreak criterion}}
proves the $3$-adic limit and the restrictions on trace parity in Theorem~\ref{ap}.

For the lifting step in Theorem~\ref{ap}, Lean compares coefficients of
$P(X)P(\omega X)P(\omega^2 X)=\prod_i(X^3-x_i^3)$,
where $\omega$ is a primitive cube root of unity and the $x_i$ are the roots of $P$ with multiplicity.
In Corollary~\ref{tests}, \code{Pisot.progression\_\allowbreak mod\_nine} gives the test modulo $9$ and
\code{Pisot.progression\_\allowbreak real} handles a dominant real conjugate.
Lean also proves the conclusions of the four examples and Corollary~\ref{family} (\code{sparse\_family}). In the second cubic example it computes the ninth power sum directly in terms of $B$.
The \href{\repo/blob/\revision/checks/axioms.txt}{verification record} lists the statements and their axioms.

\paragraph{Use of AI.}
OpenAI Codex assisted with the proofs, the Lean formalization and the manuscript, including Theorem~\ref{powers} and the extension of Corollary~\ref{family} to all positive $A$. Comments from Claude and Gemini informed revisions of earlier drafts.

\end{document}